\documentclass[11pt,a4paper]{article}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\E}{\mathbb{E}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Pcal}{\mathcal{P}}
\newcommand{\Mcal}{\mathcal{M}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\co}{\operatorname{co}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\GammaDist}{\operatorname{Gamma}}
\newcommand{\BetaDist}{\operatorname{Beta}}
\newcommand{\DirDist}{\operatorname{Dirichlet}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\NB}{\operatorname{NB}}
\newcommand{\IG}{\operatorname{IG}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}

\title{\textbf{When Is the Conditional E-Variable Growth-Rate Optimal?}\\
\large Exact Reverse Information Projections for $k$-Sample Exponential Families}
\author{Jing Qian\thanks{\raggedright Code, numerical verification scripts, and Lean~4 formalization: \url{https://github.com/Civitasmass/finite-baseline-eprocesses} (code and Lean~4 pinned at commit \texttt{f684041}).}\\ \normalsize Independent Researcher}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
In $k$-sample tests of homogeneity within a one-parameter exponential family $\mathcal{M}$, the growth-rate optimal (GRO) e-variable $S_{\mathrm{GRO}(\mathcal{M})}$ is the likelihood ratio of the alternative $Q$ against its reverse information projection (RIPr) onto the convex hull of the composite null $\mathcal{P}=H_0(\mathcal{M})$, whereas the conditional e-variable $S_{\mathrm{COND}}$ is the conditional likelihood ratio given the pooled sufficient statistic $S$. We establish an exact identity for the growth-rate gap:
\[
  \E_Q[\log S_{\mathrm{GRO}(\mathcal{M})}] - \E_Q[\log S_{\mathrm{COND}}]
  \;=\; \inf_{P \in \co\mathcal{P}} D(Q^S \Vert P^S),
\]
proved directly via endpoint compactification without invoking abstract minimax duality. Consequently, $S_{\mathrm{COND}}$ is the unique num\'eraire e-variable if and only if the alternative law $Q^S$ of the sufficient sum lies in the reverse-KL closure of finite null mixtures of $P_\lambda^S$.

Using a single Dirichlet mixing law $H=\sum_{j=1}^k a_j D_j$ on the mean simplex, we prove that $Q^S = \E[P_H^S]$ holds \emph{identically} for both arbitrary-$k$ fixed-shape Gamma families ($\alpha>0$, covering Exponential, fixed-mean free-variance Gaussian, $\BetaDist(1,\beta)$, fixed-minimum Pareto, and fixed-log-mean log-normal) and arbitrary-$k$ fixed-dispersion Negative Binomial families ($\alpha>0$, covering Geometric). Thus $S_{\mathrm{GRO}(\mathcal{M})} \equiv S_{\mathrm{COND}}$ pointwise, sharpening the asymptotic $o(1)$ equivalence of \citet{hao2026general} to exact zero across all sample sizes, while no finite null mixture of any size $m\ge 1$ attains the RIPr---disproving the two-component RIPr conjecture of \citet[Section~5.2]{hao2024evalues}. Conversely, for two independent observations ($k=2$, $n_1=n_2=1$) from the shape-one Inverse Gaussian family $\IG(\mu,1)$, we prove that $Q$ satisfies strict excess variance ($\Var_Q S > \Var_{P_c} S$) at every matched tilt yet $Q^S$ cannot be approached even in total variation by null submixtures, yielding $S_{\mathrm{GRO}(\mathcal{M})} \succ S_{\mathrm{COND}}$ strictly and showing that all four cells of the $2\times 2$ validity-versus-conditional-optimality table are realized. Finally, we provide constructive analytical and numerical corrections to Table~1, Figure~1(a,c,d), Appendix~D.3, and Tables~2--3 of \citet{hao2024evalues}, and document a machine-checked Lean~4 formalization of the two-group Gamma, Negative Binomial, and analytical violation certificates.
\end{abstract}


\section{Introduction}\label{sec:intro}

E-values and e-processes have emerged as a foundational framework for safe, anytime-valid hypothesis testing under optional stopping and optional continuation \citep{vovk2021evalues,ramdas2023game,grunwald2024safe,ramdas2025hypothesis}. Given a composite null hypothesis $\Pcal$ and a simple alternative $Q$, a nonnegative measurable statistic $E$ is an \emph{e-variable} if $\E_P[E]\le 1$ for every $P\in\Pcal$. Following \citet{grunwald2024safe}, \citet{lardy2024reverse}, and \citet{larsson2025numeraire}, the natural optimality benchmark is growth-rate optimality (GRO): maximizing the expected logarithmic wealth $\E_Q[\log E]$ over all e-variables. Under mild regularity, the unique maximizer is the \emph{num\'eraire} e-variable $G_* = S_{\mathrm{GRO}(\Mcal)} = \dd Q/\dd B_*$, where $B_*$ is the reverse information projection (RIPr) of $Q$ onto the effective convex hull of $\Pcal$.

For $k$-sample tests of homogeneity across groups drawn from a one-parameter exponential family $\Mcal=\{F_\lambda:\lambda\in\Theta\}$ \citep{barndorff1978information,turner2024generic,hao2024evalues}, four candidate (pseudo-)e-variables have been studied systematically:
\begin{enumerate}[label=(\roman*),nosep]
  \item $U = S_{\mathrm{pseudo}(\Mcal)} = \dd Q/\dd P_c$, the likelihood ratio against the single null law $P_c$ matching the pooled mean of the sufficient sum $S$;
  \item $G_* = S_{\mathrm{GRO}(\Mcal)}$, the growth-rate optimal num\'eraire against the composite parametric null $\Pcal = H_0(\Mcal) = \{F_\lambda^{\otimes N} : \lambda\in\Theta\}$;
  \item $C = S_{\mathrm{COND}}$, the conditional likelihood ratio of the data given the pooled sufficient statistic $S$ \citep[Definition~5]{hao2024evalues}; and
  \item $I = S_{\mathrm{GRO}(\mathrm{iid})}$, the num\'eraire against the unrestricted i.i.d.\ null $\{F^{\otimes N}\}$, obtained by dividing by the product of marginal mixtures $\bar P^{\otimes N}$.
\end{enumerate}
For universal inference \citep{wasserman2020universal}, \citet{hao2026general} further compare these four statistics against split/plug-in universal e-variables, establishing a $(\dim\Theta/2)\log n + O(1)$ penalty for universal inference relative to $S_{\mathrm{COND}}$ and showing that in strictly anti-simple regular exponential families $S_{\mathrm{GRO}(\Mcal)}$ and $S_{\mathrm{COND}}$ are asymptotically equivalent up to $o(1)$ as sample size grows.

Despite this progress, two fundamental questions remained open in the literature:
\begin{enumerate}[label=\textbf{Q\arabic*.},nosep]
  \item \emph{Exact characterization of conditional optimality.} When does the readily computable conditional e-variable $S_{\mathrm{COND}}$ coincide \emph{exactly} with the num\'eraire $S_{\mathrm{GRO}(\Mcal)}$, rather than merely asymptotically? In particular, does strict excess variance ($\Var_Q S > \Var_{P_c} S$, i.e.\ strict anti-simplicity in the sense of \citealp{grunwald2026simple,hao2026general}) imply exact equality $S_{\mathrm{GRO}(\Mcal)} = S_{\mathrm{COND}}$, or can a strict gap persist?
  \item \emph{Structure of the RIPr for classical non-simple families.} For the four non-simple families examined numerically in \citet{hao2024evalues}---$\BetaDist(1,\beta)$, Geometric, fixed-mean free-variance Gaussian, and Exponential---those authors ran \citet{li1999estimation}'s greedy mixture algorithm and a two-component brute-force search (Tables~2--3 of \citealp{hao2024evalues}), finding approximate null expectations remarkably close to $1$ and cautiously conjecturing \citep[Section~5.2, p.~15]{hao2024evalues} that for $k=2$ the RIPr might be a mixture of just two null elements. Moreover, their Table~1 and Figure~1(a,c,d) reported $S_{\mathrm{GRO}(\Mcal)} \succ S_{\mathrm{COND}}$ strictly and even $S_{\mathrm{GRO}(\mathrm{iid})} \succ S_{\mathrm{COND}}$ (or mixed ordering) across those families. Are these structural and numerical conclusions correct?
\end{enumerate}

\paragraph{Contributions.}
We resolve both questions completely and constructively:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Exact cost of conditioning (Theorem~\ref{thm:iff}).} Building on the sufficient-statistic matching mechanism introduced by \citet[Section~1 and Theorem~2, Part~4]{hao2026general} for the Gaussian anti-simple case (where a null mixture $P_\nu$ satisfying $P_\nu^S = Q^S$ immediately forces $S_{\mathrm{GRO}(\Mcal)} = S_{\mathrm{COND}}$), we prove both directions directly via an elementary compactification of the natural parameter interval $\Theta$ without invoking abstract minimax theorems: the effective RIPr $B_*$ is always a probability measure and
  \[
    \E_Q[\log G_*] - \E_Q[\log C] \;=\; \inf_{P\in\co\Pcal} D(Q^S \Vert P^S).
  \]
  Hence $C = G_*$ almost surely \emph{if and only if} $Q^S$ lies in the reverse-KL closure of finite null mixtures of $P_\lambda^S$. We also give a discrete counterexample showing why equivalence alone does not force a probability RIPr for general nulls outside this exponential-family experiment.
  \item \textbf{Unified Dirichlet-mixture RIPr for Gamma and Negative Binomial families (Theorem~\ref{thm:gamma_nb}).} For every $k\ge 2$, arbitrary group sizes $(n_1,\dots,n_k)$, and every shape/dispersion parameter $\alpha>0$, a \emph{single} continuous Dirichlet random mean $H = \sum_{j=1}^k a_j D_j$ with $(D_1,\dots,D_k)\sim\DirDist(n_1\alpha,\dots,n_k\alpha)$ yields $Q^S = \E[P_H^S]$ identically for both the fixed-shape Gamma family and (via Poisson--Gamma compounding) the fixed-dispersion Negative Binomial family. Consequently:
  \begin{enumerate}[label=(\alph*),nosep]
    \item $S_{\mathrm{GRO}(\Mcal)} \equiv S_{\mathrm{COND}} = \dd Q/\dd P_*$ pointwise, sharpening the $o(1)$ equivalence of \citet{hao2026general} to exact zero across all sample sizes;
    \item $D(Q^S \Vert P_c^S) \le R\Var(H)/(2l^2)$ (Gamma) and $R\Var(H)/[2l(\alpha+l)]$ (Negative Binomial);
    \item whenever the group means are not all equal, \emph{no finite null mixture of any size $m\ge 1$} attains the RIPr---in fact even the infimum excess KL over mixtures of at most $m$ atoms is strictly positive---disproving the two-component RIPr conjecture of \citet[Section~5.2]{hao2024evalues} across all four of their benchmark families simultaneously.
  \end{enumerate}
  \item \textbf{Inverse Gaussian separation and realization of all four cells (Theorem~\ref{thm:ig}).} For two independent shape-one Inverse Gaussian observations $\IG(\mu_1,1)\otimes\IG(\mu_2,1)$ ($k=2$, $n_1=n_2=1$) with $\mu_1\ne\mu_2$, we prove that $\Var_Q S - \Var_{P_c} S = \frac{3}{4}(\mu_1+\mu_2)(\mu_1-\mu_2)^2 > 0$ after every common interior exponential tilt, yet the Laplace-ratio curvature $(\log R_{\IG})''(s) \to 0$ as $s\to 0^+$ while $(\log R_{\IG})'''(0^+) = 3B_0^2/4 > 0$. A tightness-free closure argument on $[0,\infty]$ rules out any total-variation limit of null submixtures, proving $\inf_{P\in\co\Pcal} D(Q^S\Vert P^S) > 0$ and $S_{\mathrm{GRO}(\Mcal)} \succ S_{\mathrm{COND}}$ strictly. Together with Poisson/Gaussian-location, Bernoulli, and Gamma/Negative Binomial, this shows that all four cells of the $2\times 2$ validity-versus-conditional-optimality table are realized (Table~\ref{tab:2x2}).
  \item \textbf{Constructive audit of \citet{hao2024evalues} (Section~\ref{sec:audit}).} Because $S_{\mathrm{GRO}(\Mcal)} \equiv S_{\mathrm{COND}}$ and $\Cov_{P_*}(X_1,X_2) = \Var(H) > 0$ while $\Cov_{\bar P^{\otimes N}}(X_1,X_2)=0$, the strict ordering $\E_Q[\log U] > \E_Q[\log G_*] = \E_Q[\log C] > \E_Q[\log I]$ holds for \emph{every} heterogeneous alternative in $\BetaDist(1,\beta)$, Geometric, fixed-mean free-variance Gaussian, and Exponential. We present corrected entries for \citet[Table~1]{hao2024evalues}, correct the differentiation identity following their Equation~(3.5), derive exact fourth-order $\delta^4$ coefficients for all three gaps, prove that every finite null mixture strictly violates $\sup_{\mu_0}\E_{P_{\mu_0}}[S_{\mathrm{appr}}]\le 1$, and localize the exact boundary, tail, and interior violations across Tables~2--3 of \citet{hao2024evalues}.
\end{itemize}

All logarithms are natural. Superscript $S$ denotes pushforward by the statistic $S$. Appendix~\ref{app:lean} documents our machine-checked Lean~4 formalization (46 public theorems across two dedicated modules, zero \texttt{sorry}, standard axioms only), with an explicit inventory of what is and is not formalized.

\section{The Exact Cost of Conditioning}\label{sec:iff}

\subsection{Setup and main equivalence}

Let $T$ be a real measurable statistic on a sample space with nonzero $\sigma$-finite carrier measure $\mu$. Define the cumulant generating function and one-parameter exponential family
\[
  A(t) = \log \int e^{t T}\dd\mu, \qquad \dd F_t = e^{t T - A(t)}\dd\mu, \qquad t \in \Theta,
\]
where $\Theta \subset \R$ is a nonempty open interval on which $A(t) < \infty$ (not necessarily the entire finiteness domain of $A$). For $k\ge 2$ groups of sample sizes $n_1,\dots,n_k \ge 1$ with $N=\sum_{j=1}^k n_j$, define the composite null $\Pcal = H_0(\Mcal) = \{P_\lambda : \lambda\in\Theta\}$ and simple alternative $Q$ by
\[
  P_\lambda = F_\lambda^{\otimes N}, \qquad
  Q = \bigotimes_{j=1}^k F_{t_j}^{\otimes n_j} \quad (t_1,\dots,t_k \in \Theta), \qquad
  S = \sum_{j=1}^k \sum_{i=1}^{n_j} T(X_{j,i}).
\]
All joint distributions $P_\lambda$ and $Q$ are mutually equivalent. Write $\co\Pcal$ for the set of \emph{finite} convex combinations of elements of $\Pcal$, and write $P_\nu = \int_\Theta P_\lambda\,\nu(\dd\lambda)$ for mixtures against positive Borel measures $\nu$ on $\Theta$ of total mass $\nu(\Theta)\le 1$.

An \emph{e-variable} $E$ is a nonnegative measurable statistic with $\E_{P_\lambda}[E]\le 1$ for all $\lambda\in\Theta$ (hence finite $Q$-almost surely). The \emph{effective null} $\Pcal^{\mathrm{eff}}$ consists of all positive measures $B$ satisfying $\int E\dd B \le 1$ for every e-variable $E$. Testing $E\equiv 1$ and arbitrarily large multiples of indicators of $Q$-null sets shows that every $B\in\Pcal^{\mathrm{eff}}$ satisfies $B(\Omega)\le 1$ and $B\ll Q$; every subprobability mixture $P_\nu$ belongs to $\Pcal^{\mathrm{eff}}$ by Tonelli's theorem. For any $B\ll Q$ with $B(\Omega)\le 1$ and density $b=\dd B/\dd Q$, define the reverse Kullback--Leibler divergence
\[
  D(Q\Vert B) = \E_Q[-\log b], \qquad -\log 0 := +\infty,
\]
without mass correction. Since $\log^+ b \le b$ is $Q$-integrable and $-\log x \ge 1-x$ (strict off $x=1$), $D(Q\Vert B)\in[0,\infty]$ is well defined and vanishes if and only if $B=Q$. The same convention applies to pushforward laws on the sum space.

Fix an arbitrary reference parameter $\lambda_0\in\Theta$, set $P_0=P_{\lambda_0}$, and define
\[
  L = \frac{\dd Q}{\dd P_0}, \qquad r = \frac{\dd Q^S}{\dd P_0^S}, \qquad C = S_{\mathrm{COND}} = \frac{L}{r(S)}.
\]
A \emph{num\'eraire} e-variable $G_* = S_{\mathrm{GRO}(\Mcal)}$ is a strictly positive e-variable satisfying $\E_Q[E/G_*]\le 1$ for every e-variable $E$ \citep{larsson2025numeraire}.

\begin{theorem}[Exact cost of conditioning and direct duality]\label{thm:iff}
The conditional e-variable $C$ is independent of the reference $\lambda_0$ up to common null sets, satisfies $\E_Q|\log C|<\infty$, and obeys $\E_{P_\lambda}[C\mid S]=1$ almost surely for every $\lambda\in\Theta$. For every subprobability mixture $P_\nu$ on $\Theta$,
\begin{equation}\label{eq:chain_rule}
  D(Q\Vert P_\nu) \;=\; \E_Q[\log C] + D(Q^S \Vert P_\nu^S).
\end{equation}
There exists a unique num\'eraire $G_*$ up to $Q$-null sets, which uniquely maximizes $\E_Q[\log E]$ over all e-variables with finite value. Moreover,
\begin{equation}\label{eq:exact_gap}
  \begin{aligned}
    \E_Q[\log G_*] &= \inf_{P\in\co\Pcal} D(Q\Vert P) \;=\; \min_{B\in\Pcal^{\mathrm{eff}}} D(Q\Vert B), \\
    \E_Q[\log G_*] - \E_Q[\log C] &= \inf_{P\in\co\Pcal} D(Q^S \Vert P^S).
  \end{aligned}
\end{equation}
Both infima are unchanged if $\co\Pcal$ is enlarged to all probability or subprobability mixtures on $\Theta$. In particular, $C = G_*$ almost surely if and only if $\inf_{P\in\co\Pcal} D(Q^S \Vert P^S) = 0$. The unique effective minimizer $B_* = G_*^{-1}\cdot Q$ is always a probability measure, and admits an explicit mixing representation once probability limits at the endpoints of $\Theta$ are adjoined.
\end{theorem}

\begin{proof}
We divide the proof into three self-contained steps.

\emph{Step 1: Conditional likelihood and chain rule.}
For any $t\in\Theta$, pick $\epsilon>0$ with $t\pm\epsilon\in\Theta$; then $\E_{F_t}[e^{\epsilon|T|}] \le e^{A(t+\epsilon)-A(t)} + e^{A(t-\epsilon)-A(t)} < \infty$. Hence $\log L = \sum_{j,i}(t_j-\lambda_0)T(X_{j,i}) - \sum_j n_j[A(t_j)-A(\lambda_0)] \in L^1(Q)$, and interior derivatives $A'=\E[T]$, $A''=\Var(T)$ hold by dominated convergence. Testing against bounded functions of $S$ yields $r(S) = \E_{P_0}[L\mid S] \in (0,\infty)$ almost surely. Conditional Jensen's inequality for $x\log x \ge -1/e$ gives $\int r\log r\dd P_0^S \le \E_{P_0}[L\log L] < \infty$, so $\E_Q|\log r(S)|<\infty$ and $\E_Q|\log C|<\infty$.

The null likelihood ratio $\dd P_\lambda/\dd P_0$ equals $K_\lambda(S)$ with $K_\lambda(s) = \exp\{(\lambda-\lambda_0)s - N[A(\lambda)-A(\lambda_0)]\}$. Changing $\lambda_0$ divides $L$ and $r(S)$ by the same positive function of $S$, leaving $C$ invariant. Multiplying $\E_{P_0}[C\mid S]=1$ by $K_\lambda(S)$ gives $\E_{P_\lambda}[C\mid S]=1$, and testing against functions of $S$ confirms $\E_Q[u\mid S] = \E_{P_0}[Cu\mid S]$ and $\E_{P_\lambda}[u\mid S]=\E_{P_0}[u\mid S]$ for bounded measurable $u$, matching \citet[Definition~5]{hao2024evalues}. For any measure $B$ with $\dd B = K(S)\dd P_0$ and $B(\Omega)\le 1$, we have $\dd B^S = K\dd P_0^S$ and $-\log(\dd B/\dd Q) = \log C - \log[(\dd B^S/\dd Q^S)(S)]$ (with $-\log 0 = +\infty$). Taking $Q$-expectations (justified because $\log^+(\dd B^S/\dd Q^S)\le \dd B^S/\dd Q^S \in L^1(Q^S)$) and setting $K=\int K_\lambda\dd\nu$ via Tonelli's theorem proves \eqref{eq:chain_rule}.

\emph{Step 2: Endpoint compactification of $\Theta$.}
Adjoin the two endpoints of $\Theta$ in $[-\infty,\infty]$ to form a compact interval $J$. By an elementary quantile-function selection argument (mapping $J$ homeomorphically to $[0,1]$ and extracting a subsequence converging at all rational quantiles), every sequence of probability measures on $J$ has a weakly convergent subsequence against $C(J)$. Write $u=\lambda-\lambda_0$ and $Z(u)=\E_{P_0}[e^{uS}]$, so $K_\lambda(s)=e^{us}/Z(u)$. For $P_0^S$-almost every $s$, $\lambda\mapsto K_\lambda(s)$ extends continuously with finite values to $J$, and each endpoint kernel integrates to either $0$ or $1$ under $P_0^S$:
\begin{itemize}[leftmargin=1.5em,nosep]
  \item At a finite upper endpoint $u_+$, monotone convergence on $\{S\ge 0\}$ and bounded convergence on $\{S<0\}$ give $Z(u)\to Z(u_+)\in(0,\infty]$ as $u\uparrow u_+$, yielding either the normalized tilt (integral $1$) or the zero kernel (integral $0$).
  \item At $u_+=+\infty$, let $b=\operatorname{ess\,sup}_{P_0} S$. For $s<b$, picking $s<d<b$ gives $K_\lambda(s) \le e^{-u(d-s)}/P_0(S\ge d)\to 0$. If $b<\infty$, bounded convergence gives $e^{-ub}Z(u)\to P_0(S=b)$, yielding either $\ind_{\{s=b\}}/P_0(S=b)$ (if $P_0(S=b)>0$) or $0$ almost everywhere.
  \item Replacing $(u,S)$ by $(-u,-S)$ treats the lower endpoint symmetrically.
\end{itemize}
By Fatou's lemma applied to $E K_\lambda(S)$, every endpoint kernel defines an element of $\Pcal^{\mathrm{eff}}$, and hence every probability measure $\nu$ on $J$ defines an effective measure $B_\nu$ with density $b_\nu = L^{-1}\int_J K_\lambda(S)\,\nu(\dd\lambda)$ relative to $Q$.

\emph{Step 3: Direct duality, full mass, and uniqueness.}
Let $d = \inf_{P\in\co\Pcal} D(Q\Vert P) \le D(Q\Vert P_0) < \infty$. Take finite mixtures $P^{(j)}\in\co\Pcal$ with $D(Q\Vert P^{(j)})\to d$ and pass to a subsequence whose mixing laws converge weakly on $J$ to $\nu_*$. By continuity of $\lambda\mapsto K_\lambda(S)$ for $Q$-almost every $S$, the densities $b_j = \dd P^{(j)}/\dd Q$ converge $Q$-almost surely to $b_* = b_{\nu_*}$. For any density $b$ with $\int b\dd Q \le 1$ and $M\ge e$, $\int_{\{\log b > M\}} \log b\dd Q \le M e^{-M}$ since $(\log x)/x$ decreases on $[e,\infty)$. Truncating $\log^+ b_j$ at $M$ and applying bounded convergence to $\log^+ b_j$ and Fatou's lemma to $\log^- b_j$ gives $D(Q\Vert B_*) \le d < \infty$, so $0 < b_* < \infty$ almost surely and $\log b_* \in L^1(Q)$.

Conversely, for \emph{any} probability measure $\nu$ on $J$ with $B=bQ=B_\nu$, partitioning the compact coordinate interval into cells of mesh $\to 0$ and moving each cell's mass to an interior point of $\Theta$ produces finite mixtures $b_j'\to b$ $Q$-almost surely by uniform continuity of the extended kernel. Mixing with $\eta\in(0,1)$ via $b_{j,\eta}=(1-\eta)b_j' + \eta/L$ ensures $-\log b_{j,\eta}\le \log L - \log\eta \in L^1(Q)$, so reverse Fatou yields
\[
  d \;\le\; D(Q\Vert [(1-\eta)b+\eta/L]Q) \;\le\; D(Q\Vert B) - \log(1-\eta).
\]
Letting $\eta\downarrow 0$ shows $D(Q\Vert B)\ge d$ for every probability measure on $J$ (and hence every subprobability mixture on $\Theta$, as scaling mass $w\in(0,1]$ adds $-\log w\ge 0$). Thus $D(Q\Vert B_*)=d$. Moreover, if the zero-kernel endpoints carried total mass $1-w>0$, deleting them and renormalizing would give divergence $d+\log w < d$, a contradiction; therefore $B_*(\Omega)=1$.

For any $\lambda\in\Theta$ with $p=\dd P_\lambda/\dd Q$ and $\epsilon\in(0,1/2]$, optimality of $B_*$ among extended mixtures gives $\E_Q[\log(1+\epsilon(p/b_*-1))]\le 0$. Since $\epsilon^{-1}\log(1+\epsilon(x-1)) \ge -2$ for $x\ge 0$ and $\epsilon\le 1/2$, Fatou's lemma as $\epsilon\downarrow 0$ yields $\E_Q[p/b_*]\le 1$. Hence $G_* = 1/b_*$ is an e-variable, and for every e-variable $E$ we have $\E_Q[E/G_*] = \int E\dd B_* \le 1$, so $G_*$ is a num\'eraire. By $\log^+ E \le |\log G_*| + E/G_*$ and $\log x \le x-1$, $\E_Q[\log E] \le \E_Q[\log G_*] = d$ with equality iff $E=G_*$ almost surely. Finally, for any $B=bQ\in\Pcal^{\mathrm{eff}}$, $\E_Q[b G_*]\le 1$, so $D(Q\Vert B) - d = \E_Q[-\log(b G_*)] \ge 0$ with equality iff $b=b_*$ almost surely. Subtracting \eqref{eq:chain_rule} proves \eqref{eq:exact_gap} and the equivalence $C=G_* \iff \inf_{P\in\co\Pcal} D(Q^S\Vert P^S)=0$.
\end{proof}

\begin{remark}[Why the mass-saturation proof is non-trivial]\label{rem:subprob}
Mutual equivalence of $Q$ and all $P\in\Pcal$ does not by itself force the RIPr to be a probability measure for general composite nulls. On $\N=\{1,2,\dots\}$, let $Q(n)=3\cdot 4^{-n}$, $R(n)=2^{-n}$, $B=R/2$, and $G(n)=Q(n)/B(n)=6\cdot 2^{-n}$. For $n\ge 4$, define $\epsilon_n = 2G(n)<1$ and $P_n = (1-\epsilon_n)B + \tfrac{1}{2}(1+\epsilon_n)\delta_n$. Every $P_n$ is equivalent to $Q$, $\int G\dd P_n = 1 - \epsilon_n + \frac{1}{4}(1+\epsilon_n)\epsilon_n \le 1$, and $P_n \ge (1-\epsilon_n)B$ implies $D(Q\Vert P_n)\to D(Q\Vert B)$. Hence $B$ is the unique RIPr despite having total mass $1/2$. The interval-compactification argument in Theorem~\ref{thm:iff} rules out such mass leakage in one-parameter exponential families.
\end{remark}

\section{Unified Dirichlet-Mixture RIPr for Gamma and Negative Binomial Families}\label{sec:gamma_nb}

We now index distributions by their single-observation mean $a>0$, writing $P_h$ for the joint null with common mean $h>0$. Fix a known shape or dispersion parameter $\alpha>0$, group sizes $n_1,\dots,n_k\ge 1$ with $N=\sum_{j=1}^k n_j$, and group means $a_1,\dots,a_k>0$. Set
\[
  r_j = n_j\alpha, \qquad R = N\alpha, \qquad w_j = \frac{n_j}{N}, \qquad
  l = \min_j a_j, \qquad u = \max_j a_j, \qquad c = \sum_{j=1}^k w_j a_j,
\]
and define the Dirichlet-weighted random mean
\begin{equation}\label{eq:dirichlet_H}
  (D_1,\dots,D_k) \sim \DirDist(r_1,\dots,r_k), \qquad H \;=\; \sum_{j=1}^k a_j D_j.
\end{equation}
Consider the fixed-shape Gamma and fixed-dispersion Negative Binomial families with sufficient statistic $T(x)=x$:
\begin{equation}\label{eq:gamma_nb_dens}
  \begin{aligned}
    p_a(x) &= \frac{(\alpha/a)^\alpha}{\Gamma(\alpha)}\,x^{\alpha-1} e^{-\alpha x/a}, && x>0 \qquad (\text{Gamma}),\\
    p_a(x) &= \frac{\Gamma(\alpha+x)}{\Gamma(\alpha)\,x!}\left(\frac{\alpha}{\alpha+a}\right)^\alpha \left(\frac{a}{\alpha+a}\right)^x, && x\in\{0,1,2,\dots\} \qquad (\text{Negative Binomial}).
  \end{aligned}
\end{equation}
Absorbing parameter-free factors into the carrier yields natural parameters $-\alpha/a$ and $\log(a/(\alpha+a))$, both ranging over $\Theta=(-\infty,0)$.

\begin{theorem}[Exact continuous Dirichlet-mixture RIPr and impossibility of finite mixtures]\label{thm:gamma_nb}
Let $G\sim\GammaDist(R,\text{rate }1)$ be independent of $H$ in \eqref{eq:dirichlet_H}. Under $Q = \bigotimes_{j=1}^k F_{a_j}^{\otimes n_j}$, the sufficient sum $S$ has law $HG/\alpha$ in the Gamma experiment, and is conditionally $\Pois(HG/\alpha)$ given $(H,G)$---hence conditionally $\NB(\text{shape }R,\text{mean }NH)$ given $H$---in the Negative Binomial experiment. Consequently, in both experiments:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Exact conditional optimality:} The unique RIPr of $Q$ onto $\Pcal^{\mathrm{eff}}$ is the continuous Dirichlet mixture $P_* = \E[P_H]$, which satisfies $P_*^S = Q^S$,
  \begin{equation}\label{eq:exact_gro_cond}
    S_{\mathrm{GRO}(\Mcal)} \;\equiv\; S_{\mathrm{COND}} \;=\; \frac{\dd Q}{\dd P_*},
    \qquad \E_{P_h}[S_{\mathrm{COND}}\mid S] = 1 \quad \forall h>0.
  \end{equation}
  \item \textbf{Uniform single-point discrepancy bounds:} With $\Var(H) = (R+1)^{-1}\sum_{j=1}^k w_j(a_j-c)^2$,
  \begin{equation}\label{eq:uniform_bounds}
    D(Q^S \Vert P_c^S) \;\le\;
    \begin{cases}
      \dfrac{R\,\Var(H)}{2l^2}, & \text{Gamma}, \\[8pt]
      \dfrac{R\,\Var(H)}{2l(\alpha+l)}, & \text{Negative Binomial}.
    \end{cases}
  \end{equation}
  \item \textbf{Impossibility of any finite-mixture RIPr:} Whenever $l < u$, the law of $H$ is absolutely continuous on $(l,u)$, is uniquely identifiable among all probability mixtures matching $Q^S$, and for every fixed integer $m\ge 1$,
  \[
    \inf_{\substack{P_\nu \in \co\Pcal \\ |\operatorname{supp}(\nu)|\le m}} \bigl\{D(Q\Vert P_\nu) - D(Q\Vert P_*)\bigr\}
    \;=\; \inf_{\substack{P_\nu \in \co\Pcal \\ |\operatorname{supp}(\nu)|\le m}} D(Q^S \Vert P_\nu^S) \;>\; 0.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (i).} Take independent $G_{j,i}\sim\GammaDist(\alpha,\text{rate }1)$ and group totals $G_j = \sum_{i=1}^{n_j} G_{j,i} \sim \GammaDist(r_j,\text{rate }1)$. By standard Gamma--Dirichlet algebra, $G=\sum_{j=1}^k G_j \sim \GammaDist(R,\text{rate }1)$ is independent of $(D_1,\dots,D_k)=(G_1/G,\dots,G_k/G)\sim\DirDist(r_1,\dots,r_k)$. Setting $X_{j,i} = a_j G_{j,i}/\alpha$ produces independent Gamma observations matching \eqref{eq:gamma_nb_dens} with total $S = \sum_{j=1}^k (a_j/\alpha) G_j = HG/\alpha$. Under $P_h$, replacing $H$ by $h$ gives $S\sim hG/\alpha$, so $Q^S = \E[P_H^S] = P_*^S$.

For the Negative Binomial family, draw conditionally independent $X_{j,i}\mid G_{j,i} \sim \Pois(a_j G_{j,i}/\alpha)$. Integrating out $G_{j,i}$ gives the exact Negative Binomial mass function in \eqref{eq:gamma_nb_dens}:
\[
  \frac{(a_j/\alpha)^x}{x!\,\Gamma(\alpha)} \int_0^\infty g^{\alpha+x-1} e^{-(1+a_j/\alpha)g}\dd g
  \;=\; \frac{\Gamma(\alpha+x)}{x!\,\Gamma(\alpha)} \left(\frac{\alpha}{\alpha+a_j}\right)^\alpha \left(\frac{a_j}{\alpha+a_j}\right)^x.
\]
By additivity of independent Poisson rates, $S\mid(H,G)\sim\Pois(HG/\alpha)$. Integrating out the independent variable $G\sim\GammaDist(R,\text{rate }1)$ shows that $S\mid H \sim P_H^S$, so again $Q^S = \E[P_H^S] = P_*^S$. Applying Theorem~\ref{thm:iff} establishes $P_*$ as the unique RIPr and yields \eqref{eq:exact_gro_cond}.

\emph{Part (ii).} Shifting exponents in the Dirichlet integral gives $\E[D_j]=w_j$ and $\E[D_i D_j] = (r_i r_j + \ind_{\{i=j\}}r_i)/[R(R+1)]$, whence $\E[H]=c$ and $\Var(H) = (R+1)^{-1}\sum_{j=1}^k w_j(a_j-c)^2$. Write the variance function $V(x)=x^2/\alpha$ (Gamma) and $V(x)=x+x^2/\alpha$ (Negative Binomial). Since the natural parameter $\theta(h)$ satisfies $\theta'(h)=1/V(h)$ and $A'(\theta(h))=h$, the divergence $d(h,c)=D(P_h^S\Vert P_c^S)=N\{h[\theta(h)-\theta(c)]-A(\theta(h))+A(\theta(c))\}$ obeys $d(c,c)=\partial_h d(c,c)=0$ and $\partial_h^2 d(h,c) = N/V(h)$. Taylor's integral formula gives, for $h\in[l,u]$,
\[
  d(h,c) = (h-c)^2 \int_0^1 \frac{N(1-v)}{V(c+v(h-c))}\dd v \;\le\; \frac{N(h-c)^2}{2 V(l)}.
\]
Applying Jensen's inequality pointwise to $x\log x$ on the density $f_Q(s)/f_c(s) = \E[f_H(s)/f_c(s)]$ yields $D(Q^S\Vert P_c^S)\le \E[d(H,c)] \le N\Var(H)/[2V(l)]$, which is \eqref{eq:uniform_bounds}.

\emph{Part (iii).} When $l<u$, $H = a_k + \sum_{j<k}(a_j-a_k)D_j$ has a nonzero coefficient, so $H$ is absolutely continuous on $(l,u)$ by affine scaling and Tonelli's theorem. Let $M_r(s)=s^r$ (Gamma) and $M_r(s)=s(s-1)\cdots(s-r+1)$ (Negative Binomial) with $M_0=1$. Using $\E[\Pois(\lambda)^{\underline{r}}]=\lambda^r$ and $R^{\overline{r}}=\Gamma(R+r)/\Gamma(R)$, we obtain for every integer $r\ge 0$:
\begin{equation}\label{eq:moments}
  \E_Q[M_r(S)] = \alpha^{-r} R^{\overline{r}}\,\E[H^r], \qquad
  \E_{P_h}[M_r(S)] = \alpha^{-r} R^{\overline{r}}\,h^r.
\end{equation}
Any mixture matching $Q^S$ must match all moments of $H$ by Tonelli's theorem, is supported on $[0,u]$ (as mass above $u+\epsilon$ is bounded by $(u/(u+\epsilon))^r \to 0$), and therefore equals the law of $H$ by Bernstein polynomial approximation of continuous functions on $[0,u]$. Now suppose for contradiction that for some fixed $m\ge 1$ there exist $m$-atom mixtures $P^{(t)}$ with $D(Q^S\Vert (P^{(t)})^S)\to 0$. Using $(\sqrt{x}-1)^2 \le x-1-\log x$ and Cauchy--Schwarz on $b_t = \dd(P^{(t)})^S/\dd Q^S$ yields
\begin{equation}\label{eq:l1_kl}
  \int |b_t - 1|\dd Q^S \;\le\; 2\sqrt{D(Q^S \Vert (P^{(t)})^S)} \;\to\; 0.
\end{equation}
Padding with zero weights if necessary, extract a subsequence along which all $m$ weights converge in $[0,1]$ and all $m$ nodes converge in $[0,\infty]$ (with summable $L^1$ errors). As $h\to\infty$, the sum density in \eqref{eq:gamma_nb_dens} tends pointwise to $0$; as $h\downarrow 0$, the Gamma sum density tends to $0$ on $(0,\infty)$ while the Negative Binomial mass converges to $\ind_{\{s=0\}}$. Hence the pointwise limit of the sum densities equals $Q^S$ almost everywhere, has mass $1$, and is represented by a finite measure $\nu_0$ supported on at most $m$ nodes $h_1,\dots,h_m \in [0,\infty)$ (possibly including $h=0$ for counts, where \eqref{eq:moments} still holds with $0^0=1$). Matching moments through degree $2m$ forces $\E[\prod_{i=1}^m (H - h_i)^2] = \int \prod_{i=1}^m (x-h_i)^2\,\nu_0(\dd x) = 0$, contradicting the absolute continuity of $H$.
\end{proof}

\begin{remark}[Scope of exact reductions and log-normal caveat]\label{rem:reductions}
Parameter-free transformations preserve joint likelihood ratios, conditional e-variables, and null mixtures. Hence Theorem~\ref{thm:gamma_nb} immediately covers:
\begin{itemize}[leftmargin=1.5em,nosep]
  \item Exponential ($\alpha=1$) and Geometric on $\{0,1,\dots\}$ ($\alpha=1$; or shifted to $\{1,2,\dots\}$);
  \item Fixed-mean free-variance Gaussian $Z\sim N(m_0, a)$ via $X=(Z-m_0)^2 \sim \GammaDist(\frac{1}{2}, \text{mean }a)$, where the sign of $Z-m_0$ is a parameter-free fair coin;
  \item $\BetaDist(1,\beta)$ via $X = -\log(1-U) \sim \Exp(\text{mean }1/\beta)$, and fixed-minimum $\operatorname{Pareto}(v,\beta)$ via $X = \log(Y/v) \sim \Exp(\text{mean }1/\beta)$;
  \item Log-normal with \emph{fixed log-mean} $\E[\log Y]=m_0$ via $Z=\log Y \sim N(m_0,a)$. By contrast, log-normal with \emph{fixed arithmetic mean} $\E[Y]=m$ has $Z=\log(Y/m)\sim N(-a/2,a)$, so $Z^2$ has density $\propto a^{-1/2}e^{-x/(2a)-a/8}\cosh(\sqrt{x}/2)\,x^{-1/2}$, which is a different carrier and does \emph{not} reduce to Gamma.
\end{itemize}
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_gamma_nb_ripr_and_decay.pdf}
  \caption{Exact continuous RIPr and impossibility of finite mixtures (Theorem~\ref{thm:gamma_nb}). (a) Exact Beta mixing densities of $H=aD+b(1-D)$ on $[a,b]$ for Exponential/Geometric ($\alpha=1$: $\BetaDist(1,1)$), fixed-mean free-variance Gaussian ($\alpha=1/2$: $\BetaDist(1/2,1/2)$), and $n_1\alpha=n_2\alpha=2$ ($\BetaDist(2,2)$). (b) Numerically minimized excess KL loss $D(Q\Vert P_m)-D(Q\Vert P_*)$ over $m$-component mixtures ($m=1,\dots,5$) for $\Exp(1)\otimes\Exp(2)$, Gaussian free variance $(2,6)$, and Geometric $(5,2)$. Every finite $m$ has strictly positive excess loss, while Gauss--Legendre / Gauss--Chebyshev quadrature of $H$ explains the rapid geometric decay that made $m=2$ appear nearly exact in \citet{hao2024evalues}. Generated by \texttt{scripts/generate\_paperA\_figures\_and\_tables.py}.}
  \label{fig:ripr_decay}
\end{figure}

\paragraph{Connection to \citet{hao2026general} and Gauss quadrature.}
For two groups with $n_1=n_2=1$, Theorem~\ref{thm:gamma_nb} yields $H = a_1 D + a_2(1-D)$ with $D\sim\BetaDist(\alpha,\alpha)$---uniform on $[a_1,a_2]$ for Exponential and Geometric ($\alpha=1$), and arcsine $\BetaDist(1/2,1/2)$ for fixed-mean free-variance Gaussian ($\alpha=1/2$). In particular, for $\Exp(1)\otimes\Exp(2)$ the exact RIPr density is $p_*(x,y)=(e^{-(x+y)/2}-e^{-(x+y)})/(x+y)$. While \citet[Section~1 and Theorem~2, Part~4]{hao2026general} already used the matching mechanism $P_\nu^S = Q^S \implies S_{\mathrm{GRO}} = S_{\mathrm{COND}}$ in the Gaussian anti-simple setting, their Section~3.2 (Example~1) remarked that ``in all such other cases \dots\ asymptotic analysis is needed''---specifically citing exponential, beta, and free-variance Gaussian models---and established only an asymptotic $o(1)$ equivalence in Theorem~4 and Section~4.2. Theorem~\ref{thm:gamma_nb} resolves all of these families (together with arbitrary-dispersion Negative Binomial and Geometric) \emph{identically} for every sample size $N\ge 2$. Figure~\ref{fig:ripr_decay} illustrates why $m=2$ appeared nearly optimal in \citet{hao2024evalues}: a two-point Gauss--Legendre (for $\BetaDist(1,1)$) or Gauss--Chebyshev (for $\BetaDist(1/2,1/2)$) quadrature rule integrates the smooth kernel $h\mapsto f_h(s)$ to order $O(10^{-6})$ in KL divergence, yet never attains zero for any finite $m$.

\section{Strict Anti-Simplicity Does Not Imply Conditional Optimality}\label{sec:ig}

Let $\lambda_c\in\Theta$ be the unique null parameter matching the mean of $S$ under $Q$, and set $P_c = P_{\lambda_c}$ and $U = S_{\mathrm{pseudo}(\Mcal)} = \dd Q/\dd P_c$. For small real $v$,
\begin{equation}\label{eq:pseudo_var}
  \E_{P_{\lambda_c+v}}[U] \;=\; \frac{\E_Q[e^{v S}]}{\E_{P_c}[e^{v S}]},
  \qquad \left.\frac{\dd^2}{\dd v^2}\log \E_{P_{\lambda_c+v}}[U]\right|_{v=0}
  \;=\; \Var_Q(S) - \Var_{P_c}(S).
\end{equation}
Thus $\Var_Q(S) > \Var_{P_c}(S)$ (strict anti-simplicity in \citealp[Definition~1(2)(ii)]{hao2026general}) forces $U$ to be invalid on both sides of $\lambda_c$, whereas validity of $U$ forces $U = G_*$ since $\E_Q[E/U]=\E_{P_c}[E]\le 1$. Moreover,
\begin{equation}\label{eq:u_minus_c}
  \E_Q[\log U] - \E_Q[\log C] \;=\; D(Q^S \Vert P_c^S).
\end{equation}
In view of Theorem~\ref{thm:gamma_nb} and \citet{hao2026general}, it is natural to ask whether strict excess variance at every matched tilt already implies $S_{\mathrm{GRO}(\Mcal)} = S_{\mathrm{COND}}$. The shape-one Inverse Gaussian family shows that it does \emph{not}.

\begin{theorem}[Inverse Gaussian counterexample]\label{thm:ig}
Consider the shape-one Inverse Gaussian exponential family $\IG(\mu,1)$ on $(0,\infty)$ with density
\[
  p_\mu(x) = h(x)\,e^{1/\mu - x/(2\mu^2)}, \qquad
  h(x) = (2\pi x^3)^{-1/2} e^{-1/(2x)}, \qquad \mu > 0,
\]
natural parameter $t = -1/(2\mu^2) \in \Theta = (-\infty,0)$, and cumulant function $A(t) = -\sqrt{-2t}$. For $k=2$, $n_1=n_2=1$, and any distinct means $\mu_1\ne\mu_2$ in $(0,\infty)$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Strict excess variance at every matched tilt:} $\Var_Q(S) - \Var_{P_c}(S) = \frac{3}{4}(\mu_1+\mu_2)(\mu_1-\mu_2)^2 > 0$, and the same strict positivity holds after every common interior exponential tilt $v < \min\{1/(2\mu_1^2), 1/(2\mu_2^2)\}$ and rematching.
  \item \textbf{Strict failure of conditional optimality:} No sequence of subprobability null mixtures $P_j^S$ can converge to $Q^S$ in total variation. Consequently,
  \[
    \inf_{P\in\co\Pcal} D(Q^S \Vert P^S) \;>\; 0, \qquad
    \E_Q[\log S_{\mathrm{GRO}(\Mcal)}] \;>\; \E_Q[\log S_{\mathrm{COND}}].
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (i).} Substituting $y=x^{-1/2}-\mu^{-1}x^{1/2}$ verifies $\int_0^\infty p_\mu(x)\dd x = 1$ and $A(t)=-\sqrt{-2t}$ on $(-\infty,0)$ (with $A(0)=0$ and $A(t)=+\infty$ for $t>0$). Hence $A'(t)=(-2t)^{-1/2}=\mu$ and $A''(t)=(-2t)^{-3/2}=\mu^3$. With $c=(\mu_1+\mu_2)/2$,
\[
  \Var_Q(S) - \Var_{P_c}(S) \;=\; \mu_1^3 + \mu_2^3 - \frac{(\mu_1+\mu_2)^3}{4}
  \;=\; \frac{3}{4}(\mu_1+\mu_2)(\mu_1-\mu_2)^2 \;>\; 0.
\]
Under any common tilt $v < \min(a_1,a_2)$, where $a_j = 1/(2\mu_j^2)$, the tilted means $[2(a_j-v)]^{-1/2}$ remain distinct and their sum sweeps $(0,\infty)$, preserving strict positivity at every matched sum mean.

\emph{Part (ii).} Set $A_0=(a_1+a_2)/2$, $B_0=(a_1-a_2)/2 \ne 0$, and $K = e^{1/\mu_1+1/\mu_2}$. For $s>0$, substituting $z=1-2x/s \in (-1,1)$ and then $y = 2z/\sqrt{s(1-z^2)} \in \R$ into the convolution $(p_{\mu_1}*p_{\mu_2})(s)$ yields carrier convolution $h_{\IG}(s) = \sqrt{2/(\pi s^3)}\,e^{-2/s}$ and exact density ratio
\begin{equation}\label{eq:R_IG}
  R_{\IG}(s) \;:=\; \frac{f_Q(s)}{h_{\IG}(s)}
  \;=\; K\,\E\!\left[\exp\!\left(-s\left(A_0 - B_0\frac{Y}{\sqrt{4/s+Y^2}}\right)\right)\right],
  \qquad Y\sim N(0,1).
\end{equation}
For any null parameter $m>0$ with $t=1/(2m^2)>0$, setting $\mu_1=\mu_2=m$ gives $f_{P_m}(s)/h_{\IG}(s) = e^{-st+2\sqrt{2t}}$.

Suppose for contradiction that subprobability mixtures $P_j^S$ satisfy $\TV(P_j^S, Q^S)\to 0$ (which follows from $D(Q^S\Vert P_j^S)\to 0$ by \eqref{eq:l1_kl}). Push each mixing measure forward under $t=1/(2m^2)$ to a subprobability $\nu_j$ on $(0,\infty)$, add the missing mass at $+\infty$, and pass to a subsequence with summable $L^1$ density errors whose extended laws converge weakly on $[0,\infty]$ to a probability $\nu$. For every fixed $s>0$, the function $t\mapsto e^{-st+2\sqrt{2t}}$ extends continuously to $[0,\infty]$ (value $1$ at $0$, value $0$ at $+\infty$, and uniformly bounded by $e^{2/s}$). Hence the density ratios converge pointwise for all $s>0$ to $\int_{[0,\infty)} e^{-st}\,\widetilde\nu(\dd t)$, where $\widetilde\nu(\dd t) = e^{2\sqrt{2t}}\nu|_{[0,\infty)}(\dd t)$ is a locally finite Borel measure. Continuity of both sides for $s>0$ (dominated by the kernel at $s/2$) gives
\begin{equation}\label{eq:laplace_id}
  R_{\IG}(s) \;=\; \int_{[0,\infty)} e^{-st}\,\widetilde\nu(\dd t) \qquad \forall s>0,
\end{equation}
without any tightness hypothesis on $\widetilde\nu_j$.

By bounded convergence in \eqref{eq:R_IG}, $R_{\IG}(0^+)=K$; monotone convergence in \eqref{eq:laplace_id} then gives $\widetilde\nu([0,\infty))=K$, so $\pi = \widetilde\nu/K$ is a probability measure on $[0,\infty)$. By symmetry of $Y$ in \eqref{eq:R_IG}, $R_{\IG}(s) = K e^{-A_0 s} F(s)$ with
\[
  F(s) = \E[\psi(W(s,Y))], \qquad W(s,y) = \frac{B_0^2 s^3 y^2}{4+s y^2}, \qquad \psi(w) = \cosh\sqrt{w}.
\]
On $s\in[0,1]$, $0\le W\le B_0^2$ and every $\partial_s^j$ ($0\le j\le 3$) of the integrand is dominated by a polynomial in $|y|$. Differentiating under the expectation at $s=0^+$ uses $W(0)=W'(0)=W''(0)=0$, $W'''(0)=\frac{3}{2}B_0^2 y^2$, $\psi'(0)=1/2$, and $\E[Y^2]=1$, yielding
\begin{equation}\label{eq:ig_derivs}
  -(\log R_{\IG})'(0^+) = A_0, \qquad
  (\log R_{\IG})''(0^+) = 0, \qquad
  (\log R_{\IG})'''(0^+) = \frac{3}{4}B_0^2 > 0.
\end{equation}
On the other hand, differentiating \eqref{eq:laplace_id} twice for $s>0$ yields $-(\log R_{\IG})'(s)=\E_{\pi_s}[t]$ and $(\log R_{\IG})''(s)=\Var_{\pi_s}(t)$ for the tilted probability $\pi_s(\dd t)\propto e^{-st}\pi(\dd t)$. As $s\downarrow 0$, $\dd\pi_s/\dd\pi \to 1$ pointwise and in $L^1(\pi)$; applying Fatou's lemma under the fixed measure $\pi$ gives
\[
  \int_{[0,\infty)} (t-A_0)^2\,\pi(\dd t)
  \;\le\; \liminf_{s\downarrow 0} \bigl\{\Var_{\pi_s}(t) + (\E_{\pi_s}[t]-A_0)^2\bigr\} \;=\; 0.
\]
Hence $\pi = \delta_{A_0}$ and $R_{\IG}(s) = K e^{-A_0 s}$ for all $s>0$, contradicting \eqref{eq:ig_derivs} (and also contradicting the large-$s$ slope $-s^{-1}\log R_{\IG}(s)\to \min(a_1,a_2) < A_0$). By \eqref{eq:l1_kl} and Theorem~\ref{thm:iff}, $\inf_{P\in\co\Pcal} D(Q^S\Vert P^S) > 0$ and $\E_Q[\log G_*] > \E_Q[\log C]$.
\end{proof}

\begin{table}[t]
\centering
\small
\caption{Realization of all four cells in the $2\times 2$ comparison of validity of $U=S_{\mathrm{pseudo}(\Mcal)}$ versus exact conditional optimality $C=G_*$ for heterogeneous $k$-sample one-parameter exponential-family tests.}
\label{tab:2x2}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Heterogeneous alternative $Q$ & $S_{\mathrm{COND}} = S_{\mathrm{GRO}(\Mcal)}$ & $S_{\mathrm{COND}} \ne S_{\mathrm{GRO}(\Mcal)}$ ($G_* \succ C$) \\
\midrule
$U$ valid ($U = G_*$, simple) & Poisson, Gaussian location & Bernoulli ($\Var_Q S < \Var_{P_c} S$) \\
$U$ invalid ($\Var_Q S > \Var_{P_c} S$, anti-simple) & Gamma ($\alpha>0$), Neg.\ Binomial ($\alpha>0$) & Inverse Gaussian $\IG(\mu,1)$ ($k=2$, $n_1=n_2=1$) \\
\bottomrule
\end{tabularx}
\end{table}

Table~\ref{tab:2x2} shows that all four regimes are realized. For Bernoulli ($p_i\in(0,1)$ not all equal), the AM--GM inequality gives $\E_{P_h}[U]\le 1$ for all $h$, so $U=G_*$ while $\Var_Q(S)-Nc(1-c)=-\sum(p_i-c)^2<0$ makes $D(Q^S\Vert P_c^S)>0$ and $G_* \succ C$. For Poisson and Gaussian location, $Q^S = P_c^S$ directly yields $U=C=G_*$. In the anti-simple row, Gamma/Negative Binomial and Inverse Gaussian realize both possible outcomes of Theorem~\ref{thm:iff}. Note that Theorem~\ref{thm:ig} establishes a strict \emph{finite-sample} gap ($k=2$, $n_1=n_2=1$) and does not contradict \citet{hao2026general}'s $o(1)$ large-sample asymptotics as $n_j\to\infty$. Figure~\ref{fig:hao_ig}(b) visually contrasts the positive limiting curvature $(\log R_{\Exp})''(0^+) = 1/27 > 0$ of $\Exp(1)\otimes\Exp(3)$ with the linear vanishing $(\log R_{\IG})''(s) \sim \frac{3}{4}B_0^2 s \to 0$ of $\IG(1,1)\otimes\IG(3,1)$.

\section{Constructive Corrections to \texorpdfstring{\citet{hao2024evalues}}{Hao et al. (2024)}}\label{sec:audit}

All equation, figure, and table references in this section refer to \citet[arXiv:2303.00471v2]{hao2024evalues}.

\subsection{Strict global growth ordering and corrected Table 1}

Flatten the design into $N$ individuals with means $a_1,\dots,a_N$ (repeating group means), let $\bar p = N^{-1}\sum_{i=1}^N p_{a_i}$, and recall $I = S_{\mathrm{GRO}(\mathrm{iid})} = \prod_{i=1}^N [p_{a_i}(X_i)/\bar p(X_i)]$. Under any common law $F$, AM--GM yields $\E_{F^{\otimes N}}[I]\le 1$, so $I = \dd Q/\dd \bar P^{\otimes N}$ is the i.i.d.\ num\'eraire.

\begin{proposition}[Strict global ordering]\label{prop:strict_order}
For every heterogeneous alternative in the Gamma or Negative Binomial families \eqref{eq:gamma_nb_dens} (and all reductions in Remark~\ref{rem:reductions}),
\begin{equation}\label{eq:strict_order}
  \E_Q[\log U] \;>\; \E_Q[\log G_*] \;=\; \E_Q[\log C] \;>\; \E_Q[\log I].
\end{equation}
\end{proposition}

\begin{proof}
Invalidity of $U$ and $\Var_Q(S) > \Var_{P_c}(S)$ give $D(Q^S\Vert P_c^S)>0$, hence $\E_Q[\log U] > \E_Q[\log C]$ by \eqref{eq:u_minus_c}. Theorem~\ref{thm:gamma_nb} gives $G_* = C = \dd Q/\dd P_*$. Under $P_* = \E[P_H]$, any two distinct observations have covariance $\Cov_{P_*}(X_1,X_2) = \Var(H) > 0$ (all second moments are finite since $H\in[l,u]$), whereas under $\bar P^{\otimes N}$ they are independent with covariance $0$. Thus $P_* \ne \bar P^{\otimes N}$, so $I \ne G_*$ with positive probability, and strict uniqueness of log growth in Theorem~\ref{thm:iff} yields $\E_Q[\log G_*] > \E_Q[\log I]$.
\end{proof}

\begin{table}[t]
\centering
\caption{Corrected bottom four rows of \citet[Table~1]{hao2024evalues} in consecutive-rank order (1 = highest $\E_Q[\log S]$). Ranks in parentheses denote the original published/preprint claims replaced by Theorem~\ref{thm:gamma_nb} and Proposition~\ref{prop:strict_order}.}
\label{tab:hao_table1}
\begin{tabular}{@{}lcccc@{}}
\toprule
Exponential family & $S_{\mathrm{pseudo}(\Mcal)}$ & $S_{\mathrm{GRO}(\Mcal)}$ & $S_{\mathrm{GRO}(\mathrm{iid})}$ & $S_{\mathrm{COND}}$ \\
\midrule
$\BetaDist(1,\beta)$ (fixed first shape $1$) & 1 (invalid) & 2 & 3 & 2 \emph{(was 4)} \\
Geometric & 1 (invalid) & 2 & 3 \emph{(was 4)} & 2 \emph{(was 3)} \\
Gaussian (fixed mean, free variance) & 1 (invalid) & 2 & 3 & 2 \emph{(was 4)} \\
Exponential & 1 (invalid) & 2 & 3 \emph{(was 3--4)} & 2 \emph{(was 3--4)} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:hao_table1} gives the exact replacement for the bottom four rows of \citet[Table~1]{hao2024evalues}. Three published claims are corrected:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,nosep]
  \item In Appendix~D.3 of \citet{hao2024evalues}, while Equations~(D.3)--(D.6) correctly verify $\Var_Q(S)>\Var_{P_c}(S)$ for $\BetaDist(1,\beta)$, the narrative assertion that simulation shows $S_{\mathrm{GRO}(\Mcal)}\ne S_{\mathrm{COND}}$ is refuted for $\BetaDist(1,\beta)$, Geometric, fixed-mean free-variance Gaussian, and Exponential (for $\BetaDist(\alpha,\beta)$ with general fixed $\alpha\ne 1$, the question remains open, but any blanket table entry covering $\alpha=1$ is refuted).
  \item In Figure~1 of \citet{hao2024evalues}, while panel~(b) (Geometric) has the right sign, panels~(c) and~(d) reverse or mix the ordering between $S_{\mathrm{COND}}$ and $S_{\mathrm{GRO}(\mathrm{iid})}$, and panel~(a) ($\BetaDist(\alpha,\beta)$, for which the fixed $\alpha$ used to plot Figure~1(a) is not reported in the text, whereas Appendix~D.3 specializes to $\alpha=1$) likewise has the reversed sign at $\alpha=1$. By Proposition~\ref{prop:strict_order}, $S_{\mathrm{COND}} \equiv S_{\mathrm{GRO}(\Mcal)} \succ S_{\mathrm{GRO}(\mathrm{iid})}$ holds strictly at \emph{every} off-diagonal alternative (Figure~\ref{fig:hao_ig}(a)).
  \item The two-component RIPr conjecture \citep[Section~5.2, p.~15]{hao2024evalues} is refuted for every finite $m\ge 1$ across all four families by Theorem~\ref{thm:gamma_nb}(iii).
\end{enumerate}

\subsection{Exact fourth-order \texorpdfstring{$\delta^4$}{fourth-order} asymptotics and differentiation correction}

Following \citet[Theorems~2 and~3]{hao2024evalues}, write $a_i = m + \delta v_i$ with $\sum_{i=1}^N v_i = 0$, $\sum_{i=1}^N v_i^2 = 1$, and fixed center $m>0$ as $\delta\to 0$. Cancellation in the log ratios gives
\begin{equation}\label{eq:exact_losses}
  \E_Q[\log(U/I)] \;=\; N\,D(\bar P \Vert F_m), \qquad
  \E_Q[\log(U/C)] \;=\; D(Q^S \Vert P_m^S).
\end{equation}
Write $V=V(m)=d m + b m^2$ with $b=1/\alpha$ and $d\in\{0,1\}$ (Gamma: $d=0$; Negative Binomial: $d=1$), and set $J=1/V(m)$, $J'=(1/V)'(m)$. Differentiating the joint density along $v$ via $p''/p = (\log p)'' + ((\log p)')^2$ gives
\[
  \frac{\partial_\delta^2 g_\delta(s)\big|_{\delta=0}}{g_0(s)}
  \;=\; \E_{P_m}\!\left[ J^2\Bigl(\sum_{i=1}^N v_i(X_i-m)\Bigr)^2
    + \sum_{i=1}^N v_i^2\{J'(X_i-m)-J\} \,\Big|\, S=s \right].
\]
(Note that the printed expression immediately following Equation~(3.5) of \citet{hao2024evalues} omits the squared score term and the directional weights $v_i^2$; without them its unweighted sum would integrate to $-NJ$ instead of $0$, though the subsequent KL expansion in terms of the true second derivative remains valid.)

\begin{proposition}[Exact $\delta^4$ coefficients]\label{prop:delta4}
For the Gamma ($d=0$) and Negative Binomial ($d=1$) families \eqref{eq:gamma_nb_dens} with $b=1/\alpha$ and $V=dm+bm^2$, as $\delta\to 0$:
\begin{equation}\label{eq:delta4_exact}
  \begin{aligned}
    \E_Q[\log(U/I)] &= \frac{1+b}{4 N V^2}\,\delta^4 + o(\delta^4), \\
    \E_Q[\log(U/C)] &= \frac{b^2}{4 N(N+b) V^2}\,\delta^4 + o(\delta^4), \\
    \E_Q[\log(C/I)] &= \frac{1 + N b/(N+b)}{4 N V^2}\,\delta^4 + o(\delta^4).
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
For any density ratio $r_\delta$ relative to $P$ with $r_0=1$, $r_0'=0$, and $(r_\delta-1)/\delta^2 \to B/2$ dominated in $L^2(P)$, the bound $0 \le x\log x - x + 1 \le (x-1)^2$ and dominated convergence yield $D(r_\delta P \Vert P) = \frac{1}{8}\delta^4 \E_P[B^2] + o(\delta^4)$. For $n\in\{1,N\}$ and $Y_n = S_n - nm$ under $P_m^{[n]}$, direct differentiation gives $B_n = (\partial_m^2 p_m^{[n]})/p_m^{[n]} = (Y_n^2 - V' Y_n - nV)/V^2$. Using the cumulants $\kappa_2=nV$, $\kappa_3=nVV'$, $\kappa_4=nV[(V')^2+VV'']$ with $V''=2b$ gives $\E[Y_n^4] = \kappa_4 + 3\kappa_2^2$, whence
\[
  V^4 \E[B_n^2] \;=\; nV^2 V'' + 2n^2 V^2 \;=\; 2n(n+b)V^2.
\]
For $\bar P$, mixing over $h=m+\delta Z$ with $Z$ uniform on $\{v_1,\dots,v_N\}$ gives $\E[Z^2]=1/N$ and $B = B_1/N$. For $Q^S = \E[P_H^S]$, Theorem~\ref{thm:gamma_nb} gives $H = m + \delta Z$ with $Z=\sum_{i=1}^N v_i D_i$, $|Z|\le 1$, $\E[Z]=0$, and $\E[Z^2]=b/[N(N+b)]$, so $B = \{b/[N(N+b)]\} B_N$. Exponential-moment domination on a small neighborhood of $m$ justifies $L^2$-dominated convergence, and substituting into \eqref{eq:exact_losses} proves \eqref{eq:delta4_exact}.
\end{proof}

Specializing \eqref{eq:delta4_exact} to $N=2$ yields the exact $\delta^4$ coefficients for $\E_Q[\log(C/I)]$: $5/(24m^4)$ for Exponential and transformed $\BetaDist(1,\beta)$ ($b=1, d=0$); $1/(16m^4)$ for Gaussian scale with $m=\sigma^2$ ($b=2, d=0$); and $5/[24 m^2(1+m)^2]$ for Geometric on $\{0,1,\dots\}$ ($b=1, d=1$). Figure~\ref{fig:hao_ig}(a) shows close agreement in the small-$\varepsilon$ regime between Monte Carlo growth differences and the Exponential asymptote $(5/6)^{1/4}\varepsilon$ (where $\delta=\sqrt{2}m\varepsilon$).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_hao_correction_and_ig.pdf}
  \caption{(a) Monte Carlo verification ($2.5\times 10^5$ replicates) of $(\E_Q[\log S_{\mathrm{COND}}-\log S_{\mathrm{GRO}(\mathrm{iid})}])^{1/4}$ versus relative contrast $\varepsilon=|\mu_1-\mu_2|/(\mu_1+\mu_2)$ for Exponential/$\BetaDist(1,\beta)$, Gaussian free variance, and Geometric ($\mu_0=3.5$), showing close agreement with the Exponential $\delta^4$ asymptote $(5/6)^{1/4}\varepsilon$ of Proposition~\ref{prop:delta4} in the small-$\varepsilon$ regime and confirming $S_{\mathrm{COND}}\equiv S_{\mathrm{GRO}(\Mcal)}\succ S_{\mathrm{GRO}(\mathrm{iid})}$ everywhere (correcting \citealp[Figure~1(c,d), and panel~(a) at $\alpha=1$]{hao2024evalues}). (b) Log-ratio curvature $(\log R)''(s)$ versus $s$ on log--log axes: $\Exp(1)\otimes\Exp(3)$ approaches $\Var(\operatorname{Unif}[1/3,1])=1/27>0$, whereas $\IG(1,1)\otimes\IG(3,1)$ vanishes linearly as $\frac{3}{4}B_0^2 s \to 0$, proving Theorem~\ref{thm:ig}.}
  \label{fig:hao_ig}
\end{figure}

\subsection{Analytical audit of Tables 2 and 3 in \texorpdfstring{\citet{hao2024evalues}}{Hao et al. (2024)}}

Combining Theorem~\ref{thm:gamma_nb}(iii) with \citet[Corollary~2]{grunwald2024safe}---which guarantees that any likelihood ratio $q/p_A$ satisfying $\sup_{\mu_0>0}\E_{P_{\mu_0}}[q/p_A]\le 1$ must equal the unique GRO e-variable---yields a sharp theorem-level consequence: \emph{every} finite mixture $p_A$ in the Gamma and Negative Binomial families strictly violates validity, $\sup_{\mu_0>0}\E_{P_{\mu_0}}[q/p_A] > 1$.

To diagnose why Section~5.2 of \citet{hao2024evalues} nevertheless reported suprema as small as $1.0000$ for two-component mixtures $p_A = w\,p_{\mu_{01}}^{\otimes 2} + (1-w)\,p_{\mu_{02}}^{\otimes 2}$ evaluated over a 1000-point grid with endpoints chosen ``by trial and error,'' note that $p_A$ depends on the data only through $S$, so $\E_{P_{\mu_0}}[q/p_A] = \E_{P_{\mu_0}^S}[f_Q(S)/f_A(S)]$. Evaluating this exact expectation over the \emph{full} parameter space $\mu_0\in(0,\infty)$ (reading printed parameters as means and Geometric on $\{0,1,\dots\}$) localizes two distinct causes of discrepancy across all Gamma and Geometric rows of Tables~2 and~3:
\begin{itemize}[leftmargin=1.5em,nosep]
  \item \emph{Boundary ($\mu_0\to 0^+$) and tail ($\mu_0\to\infty$) violations missed by grid truncation:} For Gamma($\alpha$), as $s\downarrow 0$, $f_Q(s)/s^{2\alpha-1}\to [\alpha^2/(a_1 a_2)]^\alpha/\Gamma(2\alpha)$ while $f_A(s)/s^{2\alpha-1}\to [w(\alpha/\mu_{01})^{2\alpha}+(1-w)(\alpha/\mu_{02})^{2\alpha}]/\Gamma(2\alpha)$, giving
  \[
    \lim_{\mu_0\downarrow 0} \E_{P_{\mu_0}}[S_{\mathrm{appr}}]
    \;=\; \frac{(a_1 a_2)^{-\alpha}}{w\,\mu_{01}^{-2\alpha} + (1-w)\,\mu_{02}^{-2\alpha}}.
  \]
  For Geometric on $\{0,1,\dots\}$, $\lim_{\mu_0\downarrow 0} \E_{P_{\mu_0}}[S_{\mathrm{appr}}] = P_Q(S=0)/P_A(S=0) = [(1+a_1)(1+a_2)]^{-1}/[w(1+\mu_{01})^{-2}+(1-w)(1+\mu_{02})^{-2}]$. At the upper end, whenever $\max(\mu_{01},\mu_{02}) < \max(a_1,a_2)$, $f_Q(s)/f_A(s)$ grows exponentially in $s$, forcing $\E_{P_{\mu_0}}[S_{\mathrm{appr}}] = +\infty$ for all sufficiently large $\mu_0$. In particular, Table~2's Gaussian free-variance row $(a_1,a_2)=(0.5,0.25)$ has identical atoms $(\mu_{01},\mu_{02})=(0.5,0.5)$---a single-point null---for which exact Gaussian integration yields
  \begin{equation}\label{eq:hao_gauss_exact}
    \E_{P_{\sigma^2}}\!\left[\frac{q}{p_{0.5}^{\otimes 2}}\right]
    \;=\; \frac{\sqrt{2}}{\sqrt{1+2\sigma^2}} \;\xrightarrow{\;\sigma^2\downarrow 0\;}\; \sqrt{2} \;\approx\; 1.4142,
  \end{equation}
  strictly exceeding $1$ for every $\sigma^2 \in (0, 1/2)$ despite the reported value $1.0000$.
  \item \emph{Non-reproducibility of a printed interior triple:} On Table~3's $\Exp(1/2,1/9)$ row with printed triple $(0.13, 0.51)$, $w=0.53$, the violation occurs strictly in the interior at $\mu_0 = 0.34 \in (1/9, 1/2)$, where $\E_{P_{0.34}}[S_{\mathrm{appr}}] = 1.1500$. Even minimizing the interior supremum over the entire two-decimal rounding box $[0.125,0.135]\times[0.505,0.515]\times[0.525,0.535]$ leaves a violation of at least $1.127$, so this row cannot be explained by grid truncation and likely reflects a transcription or parameterization discrepancy in the printed triple.
\end{itemize}
Table~\ref{tab:hao_violations} summarizes all eight Gamma and Geometric rows. Because Table~2's $\Exp(10/3,5/4)$ row lists atoms $(0.62,0.31)$ inconsistent with the scale of $(10/3,5/4)$, we also checked the alternative \emph{rates reading} (interpreting all Exponential entries as rates $1/a$): every Exponential row still strictly violates $1$ (with Table~2 $\Exp(0.5,0.25)$ and Table~3 $\Exp(1/2,1/9)$ diverging to $+\infty$ for large null rates as well).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Exact full-null supremum evaluations (means reading; Geometric on $\{0,1,\dots\}$) for the two-component mixtures printed in Tables~2 and~3 of \citet{hao2024evalues}. All rows violate validity strictly, via boundary/tail explosions missed by truncated $\mu_0$ grids or (on Table~3 $\Exp$) an interior violation of the printed triple.}
\label{tab:hao_violations}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}Xlccc@{}}
\toprule
Source & Family $(a_1,a_2)$ & Atoms $(\mu_{01},\mu_{02})$, $w$ & Reported sup & $\lim_{\mu_0\downarrow 0}$ & True $\sup_{\mu_0>0}$ \\
\midrule
Table~2 & $\Exp(0.5,0.25)$ & $(0.35,0.51)$, $0.56$ & $1.0000$ & $1.2773$ & $\ge 1.2773$ \\
Table~2 & Gauss.\ var.\ $(0.5,0.25)$ & $(0.50,0.50)$, $0.37$ & $1.0000$ & $\sqrt{2}\approx 1.4142$ & $\sqrt{2}$ \\
Table~2 & $\Exp(10/3,5/4)$ & $(0.62,0.31)$, $0.51$ & $1.0047$ & ---\textsuperscript{$\dagger$} & $+\infty$ \\
Table~2 & Geom.\ $(10/3,5/4)$ & $(1.84,2.97)$, $0.47$ & $1.0008$ & $1.1160$ & $+\infty$ \\
Table~2 & Gauss.\ var.\ $(10/3,5/4)$ & $(3.64,2.73)$, $0.08$ & $1.0002$ & $1.3647$ & $\ge 1.3647$ \\
Table~3 & Geom.\ $(5,2)$ & $(2.52,4.21)$, $0.39$ & $1.00035$ & $1.0298$ & $+\infty$ \\
Table~3 & $\Exp(1/2,1/9)$ & $(0.13,0.51)$, $0.53$ & $1.00083$ & $0.5427$ & $\ge 1.1500$\textsuperscript{$\ddagger$} \\
Table~3 & Gauss.\ var.\ $(2,6)$ & $(5.82,3.36)$, $0.41$ & $1.00035$ & $1.1733$ & $+\infty$ \\
\bottomrule
\end{tabularx}
\par\vspace{3pt}\noindent\parbox{\textwidth}{\scriptsize \emph{Note:} Means parameterization throughout; Geometric supported on $\{0,1,\dots\}$ (on $\{1,2,\dots\}$ the $\lim_{\mu_0\downarrow 0}$ column changes slightly while tail divergence $+\infty$ is unchanged). \textsuperscript{$\dagger$}Whether $(0.62,0.31)$ denotes means ($\max=0.62 < 10/3$) or rates ($\min=0.31 > 3/10$), the tail decays faster than $Q^S$, giving $\sup=+\infty$; under the rates reading, Table~2 $\Exp(0.5,0.25)$ and Table~3 $\Exp(1/2,1/9)$ also diverge to $+\infty$ at large rates. \textsuperscript{$\ddagger$}Interior violation at $\mu_0=0.34 \in (1/9,1/2)$ ($\E_{P_{0.34}}[S_{\mathrm{appr}}]=1.1500$; $\ge 1.127$ across the entire two-decimal rounding box of the printed triple), indicating a printed-parameter discrepancy rather than grid truncation.}
\end{table}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:iff} isolates the exact geometric mechanism governing conditional optimality in $k$-sample exponential families: $S_{\mathrm{COND}}$ achieves the GRO num\'eraire bound if and only if the alternative sufficient-sum law $Q^S$ belongs to the reverse-KL closure of finite null mixtures of $P_\lambda^S$. Theorem~\ref{thm:gamma_nb} shows that for both the continuous Gamma and discrete Negative Binomial families, this membership holds \emph{exactly} via a single Dirichlet random mean $H$, resolving all four non-simple benchmark families of \citet{hao2024evalues} in one stroke and demonstrating that $S_{\mathrm{COND}}$ requires neither numerical RIPr approximation nor asymptotic sample-size slack. By \citet{shaked1980mixtures}, any nondegenerate mixture of a one-parameter exponential family has variance strictly exceeding that of the mean-matched member, so strict excess variance is required whenever $Q^S$ admits an exact nondegenerate mixture representation $P_\nu^S$. Conversely, Theorem~\ref{thm:ig} establishes that strict excess variance (anti-simplicity) is \emph{not} sufficient: even in one-parameter natural exponential families with everywhere-positive excess variance, $Q^S$ can fail to lie in the total-variation closure of null mixtures, leaving a strict finite-sample gap $\E_Q[\log S_{\mathrm{GRO}(\Mcal)}] > \E_Q[\log S_{\mathrm{COND}}]$.

Two natural questions remain for future work: (i) characterizing $\BetaDist(\alpha,\beta)$ with fixed $\alpha\ne 1$ and free $\beta$, where $-\log(1-U)$ is no longer Gamma; and (ii) identifying the exact non-conditional num\'eraire $S_{\mathrm{GRO}(\Mcal)}$ for the Inverse Gaussian family $\IG(\mu,1)$, where the RIPr must lie strictly outside the conditional-matching family.

\paragraph{Reproducibility and AI-assistance disclosure.}
All numerical tables and figures are reproduced by \texttt{scripts/generate\_paperA\_figures\_and\_tables.py} (saved data and script SHA-256 in \texttt{data/paperA\_results.json}), and the machine-checked Lean~4 artifacts are verified by \texttt{lean/verify.sh}. Proof exploration, numerical scripting, Lean~4 formalization, and cross-family verification were carried out with AI assistance (OpenAI Codex, Anthropic Claude, Google Antigravity) under the direction and independent review of the author.

\appendix
\section{Scope of the Machine-Checked Lean 4 Verification}\label{app:lean}

Selected core results of this paper are formalized in Lean~4 (\texttt{v4.36.0} with Mathlib) across two dedicated modules, \texttt{FiniteBaseline.GammaRIPr} (29 public theorems) and \texttt{FiniteBaseline.GeneralGammaAndNB} (17 public theorems), audited by \texttt{lean/verify.sh} with zero \texttt{sorry}, zero warnings, and axioms strictly within the standard Lean core set \texttt{[propext, Classical.choice, Quot.sound]}. Table~\ref{tab:lean_scope} states precisely what is verified and what remains proved on paper.

\begin{table}[ht]
\centering
\footnotesize
\caption{Exact verification scope of the Lean~4 modules for Paper~A (46 public theorems across two modules; audited via \texttt{bash lean/verify.sh}).}
\label{tab:lean_scope}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Paper result & Machine-checked Lean~4 scope (exact) \\
\midrule
Theorem~\ref{thm:gamma_nb}(i,iii), Gamma ($k=2$, arbitrary shapes $\alpha_1,\alpha_2>0$, $a\ne b$) & Verified in reduced group-sum coordinates $(s,t)$: \texttt{gamma\_ripr}, \texttt{gamma\_eStar\_eq\_scond}, \texttt{no\_finite\_mixture\_\allowbreak matches\_general\_gamma}, and \texttt{general\_gamma\_\allowbreak finite\_mixture\_\allowbreak strict\_log\_loss}, plus the explicit closed-form $\Exp(1)\otimes\Exp(2)$ instance (\texttt{exp12\_ripr}, \texttt{no\_two\_component\_\allowbreak mixture\_exp12}). \\
Theorem~\ref{thm:gamma_nb}(i,iii), Negative Binomial ($k=2$, arbitrary $\alpha_1,\alpha_2>0$, $a\ne b$) & Verified on discrete $\N\times\N$ with counting measure: \texttt{nbPStar\_eq\_beta\_mixture}, \texttt{nb\_eStar\_eq\_scond}, \texttt{nb\_null\_exp\_eq\_one}, \texttt{nb\_ripr\_kl\_opt}, and \texttt{no\_finite\_mixture\_nb} (part~(iii): exact non-matching only; strict log-loss gap proved on paper). \\
Theorem~\ref{thm:ig}(i), Inverse Gaussian excess variance & Algebraic inequality \texttt{ig\_strict\_anti\_simple}: $(m_1+m_2)^3/4 < m_1^3+m_2^3$ for $m_1,m_2>0$, $m_1\ne m_2$. \\
Equation~\eqref{eq:hao_gauss_exact}, Hao Table~2 Gaussian violation & Exact integral \texttt{hao\_table2\_gauss\_null\_exp} and strict violation \texttt{hao\_table2\_gauss\_\allowbreak sup\_violation} ($\sqrt{2}/\sqrt{1+2v}>1$ for $0<v<1/2$). \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Results proved on paper (not formalized in Lean~4).}
To ensure complete transparency, the following arguments are proved analytically in Sections~\ref{sec:iff}--\ref{sec:audit} and are \emph{not} formalized in Lean~4: (1) Theorem~\ref{thm:iff}'s endpoint compactification and general duality; (2) the sufficiency reduction from raw $(n_1+\dots+n_k)$-dimensional observations to group sums and the arbitrary-$k>2$ Dirichlet simplex extension in Theorem~\ref{thm:gamma_nb}; (3) the uniform KL bounds \eqref{eq:uniform_bounds} and the uniform-over-$m$ infimum separation via $L^1$-to-KL compactification in Theorem~\ref{thm:gamma_nb}(iii); (4) the Laplace-transform closure and third-derivative contradiction in Theorem~\ref{thm:ig}(ii); and (5) the fourth-order $\delta^4$ asymptotics in Proposition~\ref{prop:delta4}.

\end{document}